\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={An Analogue of the Riemann Hypothesis for Kernel Powers and Dihedral Products},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, kernel powers, dihedral products, Mellin transform, Euler operators}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\D}{\mathcal D}

\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\prop}{\mathrel{\propto}}
\title{An Analogue of the Riemann Hypothesis\\
for Kernel Powers and Dihedral Products}
\author{Christopher D. Long}
\date{December 6, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Chinen's reduced form of Duursma's Riemann hypothesis
analogue for the three kernel powers in Conjecture 3.3, with exponent
at least two. Every zero of the reduced zeta polynomial lies on
$|T|=q^{-1/2}$. We also prove both of Chinen's product observations
for all nonnegative exponents of the additional factors. The binary products
belong to a larger family of dihedral forms of arbitrary harmonic order.
The zeros of an associated Mellin polynomial are simple, negative and
more than one unit apart. Their spacing lets us factor the transform
into Euler operators that preserve real-rootedness.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, kernel powers, dihedral products, Mellin transform, Euler operators.\par}

\section{The polynomial and the assertions}
For self-dual codes, Duursma's analogue of the Riemann hypothesis
\cite[Definition~4.1]{duRH} asks whether the zeta zeros lie on $|T|=q^{-1/2}$.
Under $T=q^{-s}$ this circle corresponds to the line
$\operatorname{Re}s=1/2$ on which the classical Riemann hypothesis
places the nontrivial zeros of $\zeta(s)$.
Chinen \cite[pp.~236--238]{chinen} adapted the theory of code zeta
functions \cite{du} to forms with zero coefficient of $x^n$.
In that setting the choice of polynomial matters.
For a homogeneous polynomial $W$ of degree $n$ with exact $y$-order
$m\ge2$ and a real parameter $q>1$, define $P_{W,q}$ of degree at most
$n-m$ by
\[
 [T^{n-m}]\frac{P_{W,q}(T)}{(1-T)(1-qT)}
       (xT+y(1-T))^n=\frac{W(x,y)}{q-1}.
\]
Our circle statement concerns the \emph{reduced} polynomial
\[
 Z_W(T)=(q-1)\frac{P_{W,q}(T)}{(1-T)(1-qT)}.
\]
The removed factors have zeros at $1$ and $1/q$, off the critical
circle. Chinen's Definition~2.4 asks for a common radius, and
Conjecture~3.3 specifies the radius for each of the three powers.
For the last family below we extend the integer parameter of
\cite{chinen} to real $q>1$.

\begin{theorem}\label{main}
For integers $m\ge2$ and $v,w\ge0$, all zeros of $Z_W$ lie on
$|T|=q^{-1/2}$ for each of the following choices.
\begin{align*}
 q=2:\quad & W=\{xy(x^2-y^2)\}^m(x^2+y^2)^v(x^8+14x^4y^4+y^8)^w,\\
 q=3:\quad & W=\{y(x^3-y^3)\}^m,\\
 q>1:\quad & W=\{y(x-y)\}^m(x^2+(q-1)y^2)^v.
\end{align*}
\end{theorem}

The binary cases $(v,w)=(0,0),(m,0)$ give the two powers in
Conjecture 3.3 of \cite{chinen}, since
$xy(x^4-y^4)=xy(x^2-y^2)(x^2+y^2)$. The ternary case gives its
third power. The first and last lines are the product observations on
p.~238 of that paper. Chinen had already proved the constant case
$v=0$ of the last line and the separate family $\{y(x^2-y^2)\}^m$
at $q=4$.

For all the forms below, write $W(1+t,t)=t^m f_0(t)$,
$N=n-2m$, $\deg f_0=N$. Define
\begin{equation}\label{transform}
 \mathcal Z_W(T)=\sum_{b=0}^N
 \frac{[t^b]f_0(t)}{\binom n{m+b}}T^b,\qquad
 \D_{m,N} f(z)=\sum_{b=0}^N (m+b)!(m+N-b)![z^b]f(z)\,z^b .
\end{equation}
In the last expression $[z^b]f(z)$ denotes a scalar coefficient.
For $m\ge2$ we have $\mathcal Z_W=Z_W$. Indeed, substitution gives
$[T^{n-m}]\mathcal Z_W(T)(t+T)^n=W(1+t,t)$ term by term.
Homogeneity recovers the two-variable identity and
$N+2\le n-m$ gives the degree bound. The same substitution proves
uniqueness by triangular coefficient comparison. Thus, with
$s=\sqrt q$ and $f(z)=f_0(z/s)$,
\begin{equation}\label{scale}
 n!\mathcal Z_W(z/s)=\D_{m,N}f(z).
\end{equation}
We also use \eqref{transform} for $m=0,1$ purely as a coefficient map.

\section{The harmonic product theorem}
Fix integers $\ell\ge3$, $1\le j<\ell/2$, and put
$\theta=j\pi/\ell$, $a=\tan^2\theta$, $q=1+a$. Write
\[
 X_\pm=x\pm\ii\sqrt a\,y,\qquad
 G=X_+X_-,\qquad F=\tfrac12(X_+^\ell+X_-^\ell),\qquad
 A=\frac{X_+^\ell-X_-^\ell}{2\ii\ell\sqrt a}.
\]
When $\gcd(j,\ell)=1$, $F$ coincides with $\varphi_{\ell,q}$ in
\cite[Proposition~2.1]{ky}, derived there from Yamagishi's Dickson
polynomial formulas \cite{yama}. Here we allow arbitrary $j$ in the
stated range. We have $F^2+\ell^2aA^2=G^\ell$. For $0\le c\le1$ set
$K_c=(1-c)G^\ell+cF^2$.

\begin{theorem}\label{harmonic}
For nonnegative integers $m,h,v,w$ and $c_i\in[0,1]$, let
\[
 W=A^m F^h G^v\prod_{i=1}^w K_{c_i},\qquad
 n=\ell(m+h+2w)+2v.
\]
Then $\mathcal Z_W$ has degree $n-2m$ and all its zeros have modulus
$q^{-1/2}$. No coprimality condition on $j,\ell$ is required.
\end{theorem}
For $(\ell,j)=(4,1)$ we have $A=xy(x^2-y^2)$,
$G=x^2+y^2$ and $K_{1/4}=x^8+14x^4y^4+y^8$. Thus the theorem
contains the full binary product in Theorem~\ref{main}.
It is important that the hypotheses describe products. Bounds on
individual summands in a linear combination give no such conclusion
for the sum.

The coefficient method is motivated by Duursma's work \cite{ultra}.
We give the circle and Euler arguments from \cite[Sections 2--4]{gleason}
and \cite[Section 3]{first} in the forms needed here. The main additional
step is to control the Euler shifts for products of unbounded degree.

\section{Two elementary preservation arguments}
A polynomial $f$ of degree $N$ is self-inversive if
$z^N\overline{f(1/\bar z)}$ is a constant of modulus one times $f(z)$.
\begin{lemma}\label{insert}
Let $m\ge0$ and $f$ be self-inversive with nonzero constant term.
If $\D_{m,N} f$ has $r$ unit-circle roots counted with multiplicity,
then $\D_{m,N+1}((1+cz)f)$ has at least $r+1$ for $|c|=1$.
\end{lemma}
\begin{proof}
Put $R=\D_{m,N}f$ and $E_z=z\,d/dz$. By coefficient comparison the
new polynomial is
\[
 (m+N+1-E_z)R+cz(m+1+E_z)R.
\]
The weights are symmetric, so $R(e^{2\ii t})=\kappa e^{\ii Nt}H(t)$
with $H$ real for a constant phase $\kappa$. Writing
$c=e^{-2\ii\alpha}$, the displayed expression up to a nonvanishing
factor becomes
\[
 b\cos(t-\alpha)H(t)+\sin(t-\alpha)H'(t)
 =\frac{(\sin^b(t-\alpha)H(t))'}{\sin^{b-1}(t-\alpha)},
 \qquad b=2m+N+2 .
\]
On $(\alpha,\alpha+\pi)$ the differentiated function vanishes at both
endpoints before differentiation. Rolle's theorem gives a zero in
each intervening gap, and each interior zero of multiplicity $u$
contributes another $u-1$. At the common circle point represented by
the endpoints an order $u$ of $H$ is preserved, since the leading
coefficient is multiplied, up to sign, by $b+u$. This gives the count.
\end{proof}

Starting with $1$ and inserting factors shows that $\D_{m,N}$ preserves
full circle support. For the ternary and last lines of
Theorem~\ref{main}, $f$ in \eqref{scale} is respectively
$(1+\sqrt3 z+z^2)^m$ and $(1+2z/\sqrt q+z^2)^v$, proving both
claims. For $v=0$ the latter gives $1/\binom{2m}m$ after normalization.

\begin{lemma}\label{Euler}
Let $D$ be a quadratic positive on $\R$ with nonreal roots.
Suppose $p/D^b$ is real, in lowest terms, $b\ge1$, and has decay order
$\delta=2b-\deg p>0$. For $0<t\le\delta$, applying $E+t$,
$E=x\,d/dx$, cannot increase the number of nonreal numerator roots,
counting multiplicity. Both poles increase in order by one.
For $t<\delta$ the decay order stays $\delta$.
\end{lemma}
\begin{proof}
Over $D^{b+1}$ the numerator is $(xp'+tp)D-bxpD'$. Its value
at a root $\xi$ of $D$ is $-b\xi p(\xi)D'(\xi)\ne0$.
For $t<\delta$ its degree is $\deg p+2$ with leading coefficient
$(t-\delta)\operatorname{lc}(D)\operatorname{lc}(p)$.
On either half-line $|x|^tp/D^b$ tends to zero at both ends and has
derivative $|x|^t(E+t)(p/D^b)/x$. Each half-line gains at least
one real root by Rolle's theorem, including retained multiplicities
and the two outer gaps. At zero the order is unchanged. Hence the
nonreal count cannot grow. For $t=\delta$ pass to a coefficientwise
limit from below. Each nonreal root of the nonzero limit is captured
with its multiplicity in a small disk off the real axis by Rouch\'e's
theorem, even if the degree drops.
\end{proof}

\section{Spacing of the Mellin zeros}
Use rising factorials $(y)_k=y(y+1)\cdots(y+k-1)$ with $(y)_0=1$.
\begin{lemma}\label{spacing}
Let $m\ge0$ be integral and
$B(t)=\sum_{i=0}^d b_it^i=b_0\prod_{i=1}^d(1+\alpha_i t)$,
where $b_0,\alpha_i>0$. Set
\[
 M_B(y)=\sum_{i=0}^d b_i(y)_i(y+m+1+i)_{d-i}.
\]
Its $d$ roots are simple, lie in $(-m-d,0)$ and have consecutive
spacings greater than one.
\end{lemma}
\begin{proof}
Adjoining a factor $1+\alpha t$ gives
\[
 Q(y)=(y+m+d+1)M_B(y)+\alpha yM_B(y+1).
\]
For $d=0$ this gives the single root $-(m+1)/(1+\alpha)$.
Suppose the old roots are $r_1<\cdots<r_d$ as claimed and set $L=m+d$.
The signs of $Q$ at the two ends of each interval are as follows.
\[
\begin{array}{c|cc}
 \text{interval}&\text{left}&\text{right}\\ \hline
 (-L-1,r_1-1)&(-1)^{d+1}&(-1)^d\\
 (r_i,r_{i+1}-1),\quad 1\le i<d&(-1)^{d-i+1}&(-1)^{d-i}\\
 (r_d,0)&-&+
\end{array}
\]
Indeed one summand vanishes at each endpoint and the signs of the
other follow from the old spacing and positive leading coefficient.
These $d+1$ intervals exhaust the degree, and successive intervals
are separated by a gap of length one. The new roots lie strictly inside.
\end{proof}

\section{Proof of the harmonic product theorem}
The zeros of $A$ along $y=0$ and $x=y$ are simple by the distinct
linear factors of $X_+^\ell-X_-^\ell$ and $\ell\theta=j\pi$.
The other factors are nonzero at $(1,0)$ and $(1,1)$, since there
$F^2=G^\ell\ne0$. Thus $f_0$ has exact degree $N=n-2m$ and nonzero
constant term. Absorb factors with $c_i=0$ into $G^v$ and use the
resulting $w,v$. Write $d=h+2w$, $\eta=e^{\ii\theta}$ and
\[
 L_\pm(r)=1+\eta^{\pm1}r,\qquad u=L_+(r)/L_-(r).
\]
At $(1+r/s,r/s)$ the two $X_\pm$ equal $L_\pm$. Consequently
\begin{align*}
 r^mf(r)&\prop L_-(r)^n H(u),\qquad
 H(u)=u^v(1-u^\ell)^m B(u^\ell),\\
 B(t)&=(1+t)^h\prod_{i=1}^w
 \left(\frac{c_i}{4}+\left(1-\frac{c_i}{2}\right)t+
 \frac{c_i}{4}t^2\right).
\end{align*}
Here and below $\prop$ allows a nonzero scalar independent of the
variable. The quadratic factors become $1+(4/c_i-2)t+t^2$ on
normalization. They have negative real roots, possibly repeated.
Thus Lemma~\ref{spacing} applies.

\subsection{Changing the circle into a line}
Set $R=\D_{m,N}f$ and $K=n-m+1$. Integrating each monomial by
the beta formula and putting $t=r/(z+r)$ gives for $z>0$
\begin{equation}\label{beta}
 \frac{R(z)}{(n+1)!}=\int_0^1 t^m(1-t)^{m+N}
 f\left(\frac{zt}{1-t}\right)dt
 =z^K\int_0^\infty\frac{r^mf(r)}{(r+z)^{n+2}}\,dr.
\end{equation}
With $x=(\eta-z)/(1-\eta z)$ put
\[
 S(x)=\int_1^{\eta^2}\frac{H(u)}{(1-\bar\eta xu)^{n+2}}\,du,
 \qquad D(x)=1-2\cos\theta\,x+x^2.
\]
In fact $du/dr=(\eta-\bar\eta)/L_-^2$ and
$(r+z)/L_-=-(1-\eta z)(1-\bar\eta xu)/(\eta-\bar\eta)$.
Thus \eqref{beta} gives
$R(z)\prop z^K(1-\eta z)^{-n-2}S(x)$.
The differential has a rational primitive, since
$\deg H=v+\ell(m+d)\le n$ precludes a simple-pole term.
We may therefore deform paths avoiding the pole and continue the
identity rationally. Inverting the fractional linear substitution yields
\begin{equation}\label{projective}
 D(x)^K S(x)\prop(1-\eta x)^N
 R\left(\frac{\eta-x}{1-\eta x}\right).
\end{equation}
The two roots of $D$ correspond to $z=0,\infty$ and give nonzero
values on the right by the end coefficients of $R$. The real
projective line maps onto the unit circle. It suffices to show that
all finite zeros of $S$ are real.

\subsection{Factoring the integral into Euler operators}
For $|x|<1$ integrate radially from $1$ to $0$ to $\eta^2$.
Since $\eta^{2\ell}=1$, the coefficient of $x^b$, apart from a
common nonzero factor, is
\[
 \sin((v+b+1)\theta)\binom{n+1+b}{b}
 \int_0^1 t^{v+b}(1-t^\ell)^m B(t^\ell)\,dt.
\]
Indeed the phase difference is
$\bar\eta^b(\eta^{2(v+b+1)}-1)=2\ii\eta^{v+1}\sin((v+b+1)\theta)$.
Putting $y=(v+b+1)/\ell$, the integral equals
\[
 \frac{m!}{\ell}\sum_{i=0}^d\frac{b_i}{(y+i)_{m+1}}
 =\frac{m!}{\ell}\frac{M_B(y)}{(y)_{m+d+1}} .
\]
The denominator cancels precisely the factors $b+t$ in the binomial
product indexed by $t\in\mathcal A=\{v+1+\ell i:0\le i\le m+d\}$.
The last such index is $n+1-v$. Write $J=\{1,\ldots,n+1\}\setminus
\mathcal A$. Comparing coefficients now gives
\begin{align}
 S(x)&\prop M_B\left(\frac{E+v+1}{\ell}\right)
        \prod_{t\in J}(E+t)\,s_v(x), \label{ops}\\
 s_v(x)&=\sum_{b\ge0}\sin((v+b+1)\theta)x^b
 =\frac{\sin((v+1)\theta)-x\sin(v\theta)}{D(x)}.\notag
\end{align}

The numerator of $s_v$ is real linear or a nonzero constant.
At infinity $s_v(x)=\sum_{b\ge1}\sin((b-v-1)\theta)x^{-b}$.
Apply the integer factors in increasing order. Before applying $E+t$,
all coefficients with $1\le b<t$ have vanished. Either $b\in J$
and $E+b$ killed the term, or $b\in\mathcal A$ and the sine was zero.
Thus each shift is at most the current decay order. Lemma~\ref{Euler}
keeps the numerator real-rooted and both poles present.

After these factors the decay order is at least $n+2$ by the same
argument. Each zero $\rho$ of $M_B$ gives one further shift
$v+1-\ell\rho$ strictly between $v+1$ and $n+1-v$ by
Lemma~\ref{spacing}. These shifts all preserve the decay order and
real-rootedness. If $d=0$ no such shifts are needed. Thus
\eqref{ops} has only real finite zeros, proving Theorem~\ref{harmonic}
by \eqref{projective} and completing Theorem~\ref{main}.

\paragraph{Checks.}
In \path{research/further-conjectures} of \cite{code},
\path{verify_kernel_powers.py} with option \texttt{--extended}
checks the original coefficient identities, Sturm counts, Mellin
recurrence and shifts. The program \path{verify_dihedral_kernel_products.py}
tests further embeddings, mixed factors and both degree parities.
The proofs above do not require a finite cutoff.
\paragraph{AI assistance.}
Under the direction of Christopher D. Long, OpenAI ChatGPT and Codex
assisted in developing the arguments, writing the manuscript and verification
programs, and checking the mathematics, computations and references.

\end{document}